\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=0.9in]{geometry}
\usepackage{booktabs}
\usepackage{xurl}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\let\origunderscore\_
\renewcommand{\_}{\origunderscore\allowbreak}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem*{definition}{Definition}
\theoremstyle{remark}

\newcommand{\E}{\mathbb{E}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\occ}[1]{[#1]}
\newcommand{\e}{\mathrm{e}}
\newcommand{\Ins}{I}
\newcommand{\Psh}{D}
\newcommand{\one}{\mathbf{1}}
\begin{document}
\title{The dimension of the space of homomesic pattern combinations under Lehmer code rotation}
\hypersetup{pdftitle={The dimension of the space of homomesic pattern combinations under Lehmer code rotation},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 1, 24 December 2026}
\maketitle
\begin{abstract}
Lehmer code rotation adds $1$ to every digit of the Lehmer code of a permutation, modulo the size of that digit. A statistic is homomesic if it has the same average on every orbit. Let $H(k,n)$ be the space of linear combinations of the counts of the $k!$ classical patterns of length $k$ on $S_n$ that are homomesic. We prove that for every $k$ there is an $n_0(k)$ such that
\[
 \dim H(k,n)=\sum_{r\ge0}\binom{k+1-r}{2r}\qquad\text{for all }n\ge n_0(k).
\]
The values are $1,2,4,7,12,21,37,65,\dots$ for $k=1,2,3,\dots$. The lower bound is known; the upper bound is new and confirms a conjecture from an earlier note. The proof passes to a limit in which the digits become independent points on circles. In the limit, a homomesic combination satisfies a purely combinatorial swap condition. The solutions of the swap condition form a space of dimension $2^{k-1}$ with an explicit basis, and on this space the remaining conditions become a divisibility condition for polynomials. The theorem is formalized in Lean~4.
\end{abstract}

\section{Introduction}\label{sec:intro}
Write a permutation $\sigma\in S_n$ of $\{0,\dots,n-1\}$ as a word $\sigma_0\dots\sigma_{n-1}$. Its Lehmer code is $(L_0,\dots,L_{n-1})$ with $L_p(\sigma)=|\{q>p:\sigma_q<\sigma_p\}|$. Put $m_p=n-p$. The digits satisfy $0\le L_p\le m_p-1$ and can be chosen independently. Lehmer code rotation $T$ replaces every $L_p$ by $L_p+1\bmod m_p$. A statistic $f\colon S_n\to\C$ is \emph{homomesic} if its average is the same on every orbit of $T$. Problem~4.36 of Elder, Lafreni\`ere, McNicholas, Striker, and Welch~\cite{elder} asks which permutation patterns are homomesic for this map.

For $\alpha\in S_k$ let $\occ\alpha(\sigma)$ be the number of occurrences of the classical pattern $\alpha$ in $\sigma$, that is, the number of $k$-subsets of positions on which the letters of $\sigma$ have the relative order $\alpha$. For $c\colon S_k\to\C$ put $F_c=\sum_{\alpha\in S_k}c(\alpha)\occ\alpha$, and let
\[
 H(k,n)=\{c\in\C^{S_k}:F_c\text{ is homomesic on }S_n\}.
\]
This space is defined by linear equations with rational coefficients, so its dimension is the same over $\Q$ and over $\C$. Put
\[
 a_k=\sum_{r\ge0}\binom{k+1-r}{2r},
\]
so $a_1,a_2,\dots=1,2,4,7,12,21,37,65,\dots$. Two facts are known.
\begin{enumerate}
\item[(A)] For $n\ge2k-1$ one has $\dim H(k,n+1)\le\dim H(k,n)$ \cite[Theorem~6]{combos}.
\item[(B)] For $n\ge2k-1$ one has $\dim H(k,n)\ge a_k$ \cite[Theorem~1]{lower}.
\end{enumerate}
In~\cite{lower} we also showed by computation that equality holds in (B) for $3\le k\le7$ and $n\ge2k$, and conjectured equality for all $k$ and all large $n$.

\begin{theorem}\label{thm:main}
For every $k\ge1$ there is an $n_0(k)$ such that $\dim H(k,n)=a_k$ for all $n\ge n_0(k)$.
\end{theorem}

The proof uses a limit argument and does not give a value for $n_0(k)$. Theorem~\ref{thm:main} is formalized in Lean~4; see Section~\ref{sec:formal}.

The main step is a combinatorial condition on $c$ that appears in the limit $n\to\infty$. Let $k\ge2$, $u\in S_{k-1}$, $1\le i<s\le k$. Insert a new letter into the word $u$ so that it stands in place $s$ of the new word, and choose its value next to the value of the letter $u_i$, just below it or just above it. Let $u^{+}_{i,s}\in S_k$ be the resulting word when the letter from $u_i$ is the larger of the two, and $u^{-}_{i,s}$ the word when it is the smaller. These two words differ by exchanging two letters with adjacent values. Put
\[
 d_{i,s}(u)=c(u^{+}_{i,s})-c(u^{-}_{i,s}).
\]
\begin{definition}
A function $c\colon S_k\to\C$ satisfies the \emph{swap condition} if for all $u\in S_{k-1}$ and $1\le i<k$ the number $d_{i,s}(u)$ does not depend on $s\in\{i+1,\dots,k\}$. Let $\mathcal S_k$ be the space of these functions ($\mathcal S_1=\C$).
\end{definition}
For example, if $c(\alpha)$ is the number of inversions of $\alpha$, then all $d_{i,s}(u)$ are $1$. We do not claim that a homomesic combination for finite $n$ satisfies the swap condition; we show that limits of homomesic combinations do.

\paragraph{Plan.} Section~\ref{sec:swap} proves $\dim\mathcal S_k\le2^{k-1}$. Section~\ref{sec:asym} gives the leading term of the Fourier coefficients of $F_c$ in the digits. Section~\ref{sec:limit} defines a limit space $\mathcal L_k$ and shows $\dim H(k,n)\le\dim\mathcal L_k$ for large $n$. Section~\ref{sec:sub} proves $\mathcal L_k\subseteq\mathcal S_k$, and Section~\ref{sec:count} proves $\dim(\mathcal L_k\cap\mathcal S_k)\le a_k$. With (B) this gives Theorem~\ref{thm:main}.

We write $\e(x)=e^{2\pi ix}$, $x^{(b)}=x(x+1)\cdots(x+b-1)$, and $\binom uv=0$ for $0\le u<v$ and for $u<0$.

\section{The swap condition}\label{sec:swap}
\begin{proposition}\label{prop:swap}
$\dim\mathcal S_k\le2^{k-1}$.
\end{proposition}
\begin{proof}
Let $X_k\subseteq S_k$ be the set of words in which every letter $\alpha_j$, $j\ge2$, is the smallest or the largest of $\alpha_1,\dots,\alpha_j$. Then $|X_k|=2^{k-1}$. We show by induction on $k$ that $c\in\mathcal S_k$ with $c=0$ on $X_k$ is $0$. This is clear for $k=1$. Let $k\ge2$.

For $u\in S_{k-1}$ let $c_1(u)$ and $c_k(u)$ be the values of $c$ at the words that arise by appending to $u$ a new smallest or a new largest letter. The appended letter does not change which of the other letters have adjacent values, so the swap condition for $c$ with $s\le k-1$ gives $c_1,c_k\in\mathcal S_{k-1}$. They vanish on $X_{k-1}$. By induction $c(\alpha)=0$ if the last letter of $\alpha$ is $1$ or $k$.

We claim that $c(\alpha)=0$ if exactly $m$ letters stand after the letter $1$ or exactly $m$ letters stand after the letter $k$, by induction on $m$. The case $m=0$ is done. Let $m\ge1$. Both the swap condition and the condition $c|_{X_k}=0$ are preserved if $c$ is replaced by $\alpha\mapsto c(k+1-\alpha_1,\dots,k+1-\alpha_k)$, and this exchanges the two cases of the claim. So assume that $m$ letters stand after the letter $1$. Let $a$ be the largest of them. If $a=k$, then fewer than $m$ letters stand after $k$, and $c(\alpha)=0$. Otherwise $a+1$ stands before the letter $1$. Let $\alpha'$ be the word obtained by exchanging $a$ and $a+1$. Then $c(\alpha)-c(\alpha')=d_{i,s}(u)$, where $u$ is $\alpha$ without $a$, standardized, and $i$ and $s$ are the places of $a+1$ and $a$ in $\alpha$. By the swap condition this equals $d_{i,s'}(u)$, where $s'$ is the place just before the letter $1$; it is allowed because $i<s'$. In both words of $d_{i,s'}(u)$ exactly $m-1$ letters stand after the letter $1$ (note $a\ge2$), so $d_{i,s'}(u)=0$ and $c(\alpha)=c(\alpha')$. In $\alpha'$ again $m$ letters stand after the letter $1$, and the largest of them is $a+1$. After finitely many such steps the largest is $k$.
\end{proof}
Section~\ref{sec:count} gives a basis with $2^{k-1}$ elements, so equality holds.

\section{The leading term of the Fourier coefficients}\label{sec:asym}
Let $\sigma$ be uniform on $S_n$, so the digits $L_p$ are independent and uniform on $\{0,\dots,m_p-1\}$. For positions $P=(p_1<\dots<p_r)$ and nonzero integers $\xi=(\xi_1,\dots,\xi_r)$ put
\[
 \widehat F_c(\xi;P)=\E\Bigl[F_c(\sigma)\prod_{i=1}^r\e\bigl(-\xi_iL_{p_i}/m_{p_i}\bigr)\Bigr].
\]

\paragraph{The limit operators.} Let $\Omega=\bigsqcup_{j\ge0}\{w\in[0,1]^j:w_u\ne w_v\text{ for }u\ne v\}$. We think of $w=(w_1,\dots,w_j)$ as the values of $j$ letters, listed from left to right. The \emph{chambers} of $\Omega$ are the sets on which the order of the $w_u$ is fixed. Let $\mathcal F$ be the space of functions on $\Omega$ whose restriction to every chamber extends to a smooth function on the closed chamber. For $\varphi\in\mathcal F$, an integer $\xi$, and $\kappa_\xi(t)=\int_0^t\e(-\xi x)\,dx$ put
\[
 \Ins_\xi\varphi(w)=\int_0^1\e(-\xi x)\,\varphi(x,w)\,dx,\qquad
 \Psh_\xi\varphi(w)=\sum_u\kappa_\xi(w_u)\,\frac{\partial\varphi}{\partial w_u}(w),
\]
where $(x,w)=(x,w_1,\dots,w_j)$ and the derivatives are taken inside the chambers. Both operators map $\mathcal F$ to $\mathcal F$. The first inserts a new leftmost letter, the second moves the letters that are already there. For $0<y\le1$ let $U_{\xi,y}=\Ins_\xi+y^{-1}\Psh_\xi$. Let $\varphi_c\in\mathcal F$ be the function with $\varphi_c(w)=c(\text{order of }w)$ if $j=k$ and $\varphi_c(w)=0$ if $j\ne k$. For $1>y_1>\dots>y_r>0$ and nonzero integers $\xi_i$ define
\begin{equation}\label{eq:M}
 M_c(\xi,y)=\Bigl[e^{y_r\Ins_0}\,U_{\xi_r,y_r}\,e^{(y_{r-1}-y_r)\Ins_0}\cdots U_{\xi_2,y_2}\,e^{(y_1-y_2)\Ins_0}\,U_{\xi_1,y_1}\,e^{(1-y_1)\Ins_0}\varphi_c\Bigr](\emptyset).
\end{equation}
Here $e^{s\Ins_0}\varphi=\sum_hs^h\Ins_0^h\varphi/h!$. The operator $\Ins_\xi$ takes the part of a function on $j$ letters to a function on $j-1$ letters, so only finitely many terms are nonzero. So $M_c$ is a Laurent polynomial in $y$, and it is linear in $c$.

\begin{theorem}\label{thm:asym}
Fix $k$, $\xi$, and $1>y_1>\dots>y_r>0$. Let $P=P_n$ be positions with $m_{p_i}/n=y_i+O(1/n)$. Then
\[
 \widehat F_c(\xi;P)=n^{k-r}M_c(\xi,y)+O(|c|\,n^{k-r-1})\qquad(n\to\infty),
\]
where $|c|=\max_\alpha|c(\alpha)|$ and the constant does not depend on $c$.
\end{theorem}
\begin{proof}
By linearity let $c$ be the indicator of one $\alpha\in S_k$. Then $\widehat F_c(\xi;P)=\sum_SE_S$, where $S$ runs over the $k$-sets of positions and $E_S$ is the expectation of the product of the characters and the indicator that $\sigma$ has the order $\alpha$ on $S$.

\emph{States.} Build $\sigma$ from right to left. When position $p$ is treated, $N=n-1-p$ letters are present, and the new letter gets the rank $L_p\in\{0,\dots,N\}$ among them. Put $m=N+1=m_p$. If $j$ of the letters present belong to $S$, let $g=(g_0,\dots,g_j)$, where $g_i$ counts the other letters between the $i$-th and the $(i+1)$-st letter of $S$ in the order of values. Then $\sum g_i=N-j$, and exactly $g_i+1$ of the $m$ ranks fall into the $i$-th gap. The order of the letters of $S$ that are present must agree with $\alpha$, since otherwise the indicator is $0$; so it need not be recorded, and $\alpha$ determines the gap into which the next letter of $S$ has to go. Let $f(g)$ be the conditional expectation of the product of all factors that belong to positions further to the left. At the left end $f=1$, and each position replaces $f$ by its average over the ranks, with the corresponding factor. At the right end $f$ is a number, and this number is $E_S$.

We expand $f$ in the functions
\[
 E_b(g;N)=\frac{\prod_i(g_i+1)^{(b_i)}}{(N+1)^{(B)}},\qquad b\in\Z_{\ge0}^{j+1},\ B=\sum_ib_i .
\]

\emph{Exact formulas.}
(a) If $p\notin S\cup P$, then $E_b(\,\cdot\,;N+1)$ becomes $E_b(\,\cdot\,;N)$. Indeed, the letter goes to gap $i$ with probability $(g_i+1)/m$, which multiplies the numerator by $(g_i+1+b_i)/(g_i+1)$. The expected factor is $1+B/m=(N+1+B)/(N+1)$, and this is the quotient of the denominators. So such positions do not change the coefficients.

(b) If $p\in S\setminus P$ and the letter goes to gap $i$, which is split into gaps of sizes $a$ and $g_i-a$, then $E_{(\dots,b,b',\dots)}(\,\cdot\,;N+1)$ becomes $\frac{b!\,b'!}{(b+b'+1)!}E_{(\dots,b+b'+1,\dots)}(\,\cdot\,;N)$. This is the identity $\sum_{a=0}^{g}(a+1)^{(b)}(g-a+1)^{(b')}=\frac{b!\,b'!}{(b+b'+1)!}(g+1)^{(b+b'+1)}$, the coefficient of $z^g$ in $(1-z)^{-b-1}(1-z)^{-b'-1}$, together with $(N+1)(N+2)^{(B)}=(N+1)^{(B+1)}$. The coefficients do not depend on $n$.

(c) Let $\zeta=\e(-\xi/m)$, let $v=1-\zeta^{-1}$, and suppose $|v|<1$. For $G=\sum_{l<i}(g_l+1)$ the binomial series gives
\[
 \zeta^{G}=(1-v)^{-G}=\sum_{d}v^{|d|}\prod_{l<i}\frac{(g_l+1)^{(d_l)}}{d_l!}
 =\sum_d\frac{v^{|d|}(N+1)^{(|d|)}}{\prod_ld_l!}E_d(g;N).
\]

(d) Products are expanded with $x^{(b)}x^{(d)}=\sum_j(-1)^jj!\binom bj\binom djx^{(b+d-j)}$.

\emph{Uniform estimates.} For $f=\sum_ba_bE_b$ and $R\ge1$ let $\|f\|_R=\sum_b|a_b|R^B$. Since $0\le E_b\le1$, we have $|f|\le\|f\|_1$. We say that $f=f_n$ \emph{converges} to the power series $\sum_ba_bx^b$ in $x_0,\dots,x_j$ if for every $R\ge1$ the norms $\|f_n\|_R$ are bounded for large $n$ and $\sum_b|a_b^{(n)}-a_b|R^B=O_R(1/n)$. All positions that carry a character satisfy $m\ge\delta n$ for some fixed $\delta>0$. We consider these positions; put $m'=N+1$ for the state at which an expansion is taken, so $m'\in\{m,m+1\}$.

(i) \emph{Characters.} The norm of (c) is at most $\sum_C(i R|v|)^C(m')^{(C)}/C!=(1-iR|v|)^{-m'}$, where $i\le k+1$. Since $|v|\le2\pi|\xi|/m$, this is bounded for large $n$. The coefficients of (c) converge to those of $\e(-\xi(x_0+\dots+x_{i-1}))$ with total error $O_R(1/n)$: we have $vm'=-2\pi i\xi+O(1/m)$, and replacing $(m')^{(C)}$ by $(m')^C$ changes the norm by $(1-\theta)^{-m'}-e^{\theta m'}=O(1/m)$, where $\theta=iR|v|=O(1/m)$.

(ii) \emph{Products.} If $f$ and $f^*$ converge, then so does $ff^*$, and the limit is the product of the limits. After normalization the term $j=0$ in (d) has the coefficient $\prod_{i<D}(1+B/(m'+i))$, where $D=|d|$. It lies between $1$ and $\binom{B+D}{B}\le2^{B+D}$ and differs from $1$ by at most $BD\,2^{B+D}/m'$. A term with $|j|=J\ge1$ carries at most $J!\prod_l\binom{b_l}{j_l}\binom{d_l}{j_l}$ times
\[
 \frac{(m')^{(B+D-J)}}{(m')^{(B)}(m')^{(D)}}=\frac{(m'+B)^{(D-J)}}{(m')^{(D-J)}}\cdot\frac1{(m'+D-J)^{(J)}}\le\binom{B+D-J}{B}\frac1{(m')^{(J)}}\le\frac{2^{B+D}}{m'\,J!},
\]
because $J\le\min(B,D)$ and $(m')^{(J)}\ge m'\,J!$. Since $\sum_j\prod_l\binom{b_l}{j_l}\binom{d_l}{j_l}\le2^{B+D}$, the error in the norm with radius $R$ is $O(\|f\|_{8R}\|f^*\|_{8R}/m)$. Convergence requires bounds for every radius, so the larger radius does no harm. The number of such steps is at most a constant depending on $r$, and each step raises the threshold for $n$ only by an amount depending on $R$, $k$, $r$, $\xi$, and $\delta$.

(iii) \emph{Letters of $S\setminus P$.} By (b) convergence is preserved, and the limit undergoes $\varphi\mapsto\int_0^{x_i}\varphi(\dots,t,x_i-t,\dots)\,dt$.

(iv) \emph{Positions in $S\cap P$.} If the new letter splits gap $i$ into $a$ and $g_i-a$, its rank is $\ell=G'-1$, where $G'=\sum_{l<i}(g_l+1)+(a+1)$ is a sum as in (c) for the new state. We multiply by $\zeta^{-1}\zeta^{G'}$ with (c) and (ii) and then apply (b). The limit undergoes the operation of (iii) with the additional factor $\e(-\xi(x_0+\dots+x_{i-1}+t))$ under the integral.

(v) \emph{Positions in $P\setminus S$.} Here the new letter increases one $g_i$ by $1$, and $\sum_\ell\zeta^\ell=0$ for $m>|\xi|$. Let $Z_i$ be the sum of $\zeta^\ell$ over the ranks in gap $i$. As $\sum_iZ_i=0$, the new function is
\[
 \frac1m\sum_iZ_i(g)\bigl[f(g+e_i)-f(g)\bigr],
\]
where $f(g)$ means the formal value of $\sum a_bE_b(\,\cdot\,;N+1)$ at $g$. With $G_i=\sum_{l<i}(g_l+1)$ we have $Z_i/m=(\zeta^{G_i}-\zeta^{G_{i+1}})/(m(1-\zeta))$. By (i) this converges to $\int\e(-\xi x)\,dx$ over the $i$-th gap, that is, over the interval from $x_0+\dots+x_{i-1}$ to $x_0+\dots+x_i$. From $(g_i+2)^{(b)}-(g_i+1)^{(b)}=b\,(g_i+2)^{(b-1)}$ and $(x+1)^{(b-1)}=\sum_{t\le b-1}\frac{(b-1)!}{t!}x^{(t)}$ we get
\[
 m\bigl[E_b(g+e_i;N+1)-E_b(g;N+1)\bigr]=\sum_{t=0}^{b_i-1}\gamma_t\,E_{b:b_i\to t}(g;N),\quad
 \gamma_t=m\,b_i\frac{(b_i-1)!}{t!}\,\frac{m^{(B-b_i+t)}}{(m+1)^{(B)}} .
\]
For $t=b_i-1$ this is $b_im^2/((m+B-1)(m+B))$, which differs from $b_i$ by at most $2Bb_i/m$. For $t\le b_i-2$ it equals $m^2b_i\frac{(b_i-1)!}{t!}\big/\prod_{s=0}^{b_i-t}(m+B-b_i+t+s)$. The last three factors of the denominator are at least $m$. As $B\ge b_i$ and $m\ge1$, the remaining $b_i-t-2$ factors are at least $t+1,t+2,\dots,b_i-2$, so $\gamma_t\le b_i^2/m$. The total error is $O(\|f\|_{2R}/m)$. Hence $m$ times the new function converges, and the limit undergoes $\varphi\mapsto\sum_i\bigl(\int_{\text{gap }i}\e(-\xi x)\,dx\bigr)\partial\varphi/\partial x_i$.

\emph{Conclusion.} On $\sum x_i=1$ let $w_u$ be the sum of the gaps below the letter $u$. Then the limit operations in (iii), (iv), (v) are $\Ins_0$, $\Ins_\xi$, and $\Psh_\xi$, restricted to words that agree with $\alpha$; for (v) note that the intervals add up to $\kappa_\xi(w_u)$ below $u$ and that the total $\kappa_\xi(1)$ is $0$. To the right of $p_r$ only (a) and (b) are used, and they are exact for all $N$. At $N=0$ we have $g=(0)$ and $E_b=1$. Let $Q=P\setminus S$. We obtain
\[
 E_S=\prod_{p\in Q}m_p^{-1}\cdot\bigl(e_S+O(1/n)\bigr),
\]
where $e_S$ is the value at $\emptyset$ of the product of the operators $\Ins_0$, $\Ins_{\xi_i}$, $\Psh_{\xi_i}$ in the order of the positions, applied to $\varphi_c$. By (a) and (b) both $E_S$ and $e_S$ depend on $S\setminus P$ only through the numbers $h_0,\dots,h_r$ of its elements in the $r+1$ intervals between the positions of $P$. The number of sets $S$ with given $Q$ and $h$ is $\prod_i\binom{n\Delta_i+O(1)}{h_i}$, where $\Delta_i=y_i-y_{i+1}$ with $y_0=1$, $y_{r+1}=0$, and $\sum h_i=k-r+|Q|$. The sum over $S$ is therefore $n^{k-r}\sum_{Q,h}\prod_i\frac{\Delta_i^{h_i}}{h_i!}\prod_{p_i\in Q}y_i^{-1}e_{Q,h}+O(n^{k-r-1})$, and this is the expansion of~\eqref{eq:M}.
\end{proof}

\section{The limit space}\label{sec:limit}
Let $\mathcal L_k$ be the space of all $c\colon S_k\to\C$ such that $M_c(\xi,y)=0$ for all $r\ge1$, all nonzero integers $\xi_1,\dots,\xi_r$, and all rational numbers $1>y_1>\dots>y_r>0$ with
\begin{equation}\label{eq:res}
 \sum_{i=1}^r\frac{\xi_i}{y_i}=0 .
\end{equation}

\begin{proposition}\label{prop:limit}
For every $k$ there is an $n_1(k)$ with $\dim H(k,n)\le\dim\mathcal L_k$ for $n\ge n_1(k)$.
\end{proposition}
\begin{proof}
Let $c\in H(k,n)$, let $\sum\xi_i/m_{p_i}=0$, and let $m_{p_1}>|\xi_1|$. The function $\chi=\prod\e(-\xi_iL_{p_i}/m_{p_i})$ is invariant under $T$. Hence $\widehat F_c(\xi;P)=\E[F_c\chi]=\E[\overline F\chi]$, where $\overline F$ is the average of $F_c$ over orbits. This is a constant, and $\E[\chi]=0$ because the digit $L_{p_1}$ is uniform and $m_{p_1}\nmid\xi_1$. So $\widehat F_c(\xi;P)=0$.

Let $e=(\xi,y)$ satisfy~\eqref{eq:res} with rational $y$. Let $D$ be a common denominator of the $y_i$, and take the positions with $m_{p_i}=y_iD\lfloor n/D\rfloor$. These are integers with $\sum\xi_i/m_{p_i}=0$ and $m_{p_i}=y_in+O(1)$. For large $n$ the linear functional $\lambda_{n,e}(c)=n^{r-k}\widehat F_c(\xi;P)$ vanishes on $H(k,n)$, and by Theorem~\ref{thm:asym} it converges to $\lambda_e(c)=M_c(\xi,y)$. The space $\mathcal L_k$ is the common kernel of all $\lambda_e$. Choose $e_1,\dots,e_t$ with $t=k!-\dim\mathcal L_k$ such that $\lambda_{e_1},\dots,\lambda_{e_t}$ are linearly independent. Linear independence is an open condition, so $\lambda_{n,e_1},\dots,\lambda_{n,e_t}$ are linearly independent for large $n$, and $\dim H(k,n)\le k!-t=\dim\mathcal L_k$.
\end{proof}

\section{Limits satisfy the swap condition}\label{sec:sub}
\begin{proposition}\label{prop:sub}
$\mathcal L_k\subseteq\mathcal S_k$.
\end{proposition}
For $k=1$ there is nothing to show, and for $k=2$ the swap condition is empty. Let $k\ge3$ in this section. The idea is to put two characters of large opposite frequencies on neighbouring positions. This isolates the difference of $c$ at two words that differ by exchanging two letters with adjacent values. The resulting identities for all remaining frequencies are then combined into one identity for random permutations built from blocks.

\subsection{Words as integrals over points}
A letter is now a point $(\zeta,w)\in(0,1)^2$ with a \emph{position} $\zeta$ and a \emph{value} $w$. Letters are read in the order of decreasing position, so $\zeta$ measures the distance from the right end. For an order $\tau\in S_k$ of $k$ letters and bounded measurable functions $\chi_1,\dots,\chi_k$ on $[0,1]$ let
\[
 T_\tau(\chi)=\int_{[0,1]^k}c(w_{\tau(1)},\dots,w_{\tau(k)})\prod_u\chi_u(w_u)\,dw,
\]
where $c$ of a tuple of distinct numbers is $c$ of its order. For finite signed measures $\alpha_1,\dots,\alpha_k$ on $(0,1)$ let $V_\tau(\alpha)$ be the mass that $\bigotimes\alpha_u$ gives to $\{\zeta_{\tau(1)}>\dots>\zeta_{\tau(k)}\}$, and put
\[
 \mathcal I(\alpha_1\otimes\chi_1,\dots,\alpha_k\otimes\chi_k)=\sum_{\tau\in S_k}V_\tau(\alpha)\,T_\tau(\chi).
\]
Let $\kappa_\xi$ be as in Section~\ref{sec:asym}. For $\xi\ne0$ let $A_\xi\chi=-(\chi\kappa_\xi)'$. If $\chi$ is a trigonometric polynomial, then so is $A_\xi\chi$, and it has mean $0$. We need two facts. First, integration by parts inside the chambers gives, for smooth $\chi_u$,
\begin{equation}\label{eq:Dadj}
 \int(\Psh_\xi\varphi)(w)\prod_u\chi_u(w_u)\,dw=\sum_u\int\varphi(w)\,(A_\xi\chi_u)(w_u)\prod_{v\ne u}\chi_v(w_v)\,dw .
\end{equation}
There are no boundary terms, because $\kappa_\xi(0)=\kappa_\xi(1)=0$ and because the vector field $\sum_u\kappa_\xi(w_u)\partial_u$ is tangent to the walls $w_u=w_v$. Second, for $\varphi=\varphi_c$ the left-hand side is $0$. With the letters listed in the order $\tau$ this gives, for every single $\tau$,
\begin{equation}\label{eq:sumA}
 \sum_uT_\tau(\chi_1,\dots,A_\xi\chi_u,\dots,\chi_k)=0 .
\end{equation}

Fix a level $y\in(0,1]$. Let $y_1,\dots,y_r\in(0,1)$ be distinct and different from $y$, let $\xi_1,\dots,\xi_r$ be nonzero integers, and put $\psi_i(x)=\e(-\xi_ix)$. We call $i$ a \emph{right} element if $y_i<y$ and a \emph{left} element if $y_i>y$. For $z\in(0,1)$ define the measures
\[
 \lambda_z=\delta_z-z^{-1}\one_{(0,z)}d\zeta\quad(z<y),\qquad \lambda_z=\delta_z+z^{-1}\one_{(z,1)}d\zeta\quad(z>y).
\]
In both cases $\lambda_z((0,y))=0$. For a set $I$ of elements define $g_I$ as follows. For $I=\emptyset$ it is $d\zeta\otimes1$. If all elements of $I$ are right elements and $i_0$ is the one with the smallest $y_i$, then $g_I=\lambda_{y_{i_0}}\otimes\prod_{i\ne i_0}(y_i^{-1}A_{\xi_i})\psi_{i_0}$, where the operators are applied in the order of increasing $y_i$. If all are left elements and $i_0$ is the one with the largest $y_i$, then $g_I=\lambda_{y_{i_0}}\otimes\prod_{i\ne i_0}(-y_i^{-1}A_{\xi_i})\psi_{i_0}$, where the operators are applied in the order of decreasing $y_i$. If $I$ contains elements of both kinds, then $g_I=0$.

\begin{lemma}\label{lem:word}
For $y_1>\dots>y_r$ we have
$\displaystyle M_c(\xi,y_\bullet)=\frac1{k!}\sum_{f\colon[r]\to[k]}\mathcal I\bigl(g_{f^{-1}(1)},\dots,g_{f^{-1}(k)}\bigr)$.
\end{lemma}
\begin{proof}
First let all elements be right elements. For $\varphi\in\mathcal F$ and $t\in[y_1,1]$ let $R(t,\varphi)$ be the sum over $n$ of $\frac1{n!}\sum_{f\colon[r]\to[n]}$ of the integrals that arise from $\mathcal I$ when all positions are restricted to $(0,t)$, $k$ is replaced by $n$, and $c$ is replaced by $\varphi$. For $t>y_1$ only free letters have positions in $(y_1,t)$, and their density is $1$. The leftmost of them gives $\frac{d}{dt}R(t,\varphi)=R(t,\Ins_0\varphi)$, so $R(1,\varphi)=R(y_1+0,e^{(1-y_1)\Ins_0}\varphi)$. The element $1$ has the largest position. Fix $f$ on $\{2,\dots,r\}$ and sum over $f(1)$. Either the element $1$ forms a letter with the atom $\delta_{y_1}$ and the density $\psi_1$. This letter is the leftmost one; there are $n$ choices for its name, which turns $1/n!$ into $1/(n-1)!$, and the contribution is $\Ins_{\xi_1}$. Or it multiplies the restriction to $(0,y_1)$ of the measure of a letter by $y_1^{-1}$ and applies $A_{\xi_1}$ to the density; this includes the part $-y_1^{-1}\one_{(0,y_1)}d\zeta\otimes\psi_1$ of $\lambda_{y_1}\otimes\psi_1$, because $A_\xi1=-\e(-\xi\,\cdot)$. By~\eqref{eq:Dadj} the sum of these contributions is $y_1^{-1}\Psh_{\xi_1}$. So $R(y_1+0,\varphi)=R'(y_1,U_{\xi_1,y_1}\varphi)$, where $R'$ is formed with the elements $2,\dots,r$. Induction on $r$ gives~\eqref{eq:M}.

Now change the elements with $y_i>y$ into left elements, one at a time and starting with the largest position. When $e$ is changed, let $\alpha_u\otimes\chi_u$ be the letters formed by the other elements. The element $e$ contributes to the letter $u$ either $y_e^{-1}\alpha_u|_{(0,y_e)}\otimes A_{\xi_e}\chi_u$ or, after the change, $-y_e^{-1}\alpha_u|_{(y_e,1)}\otimes A_{\xi_e}\chi_u$, in both cases together with $\delta_{y_e}\otimes\psi_e$ if $u$ contains no other element. One checks that this describes $g_I$ also when $u$ contains right elements, all of which have smaller positions, or left elements, all of which have larger positions. The measures $\alpha_u$ have no atom at $y_e$. So the first version minus the second is $y_e^{-1}\sum_u\mathcal I(\dots,\alpha_u\otimes A_{\xi_e}\chi_u,\dots)$, and this is $0$ by~\eqref{eq:sumA}.
\end{proof}

\subsection{Two large opposite frequencies}
For letters $p\ne q$, a bounded function $\theta$ on $[0,1]$, and an order $\tau$ let $\Delta^{pq}_\tau(\theta;\chi)$ be the integral of $\theta(x)\prod_{u\ne p,q}\chi_u(w_u)$ times the following difference: the letters $p$ and $q$ both get the value $x$, and we take the value of $c$ if $p$ counts as larger than $q$ minus the value if $p$ counts as smaller. Here $p$, $q$ keep the places that $\tau$ gives them.

We consider $k$ letters of two kinds: \emph{free} letters, and letters $\alpha\otimes\chi$ with a bounded density or a finite combination of atoms and bounded densities as $\alpha$, and a bounded function $\chi$. A free letter has $\alpha=d\zeta$ and $\chi=1$. Put
\begin{equation}\label{eq:N}
 \mathcal N(\theta)=\sum_{p\ne q}\sum_\tau V_\tau(\dots,\alpha_p^{\uparrow},\dots,\alpha_q^{\downarrow},\dots)\,\Delta^{pq}_\tau(\theta\chi_p\chi_q;\chi),
\end{equation}
where the letters $u\ne p,q$ have the measures $\alpha_u$ and the densities $\chi_u$, and
\[
 \alpha^{\uparrow}=[\delta_y]+y^{-1}\alpha|_{(y,1)},\qquad \alpha^{\downarrow}=[\delta_{y-}]-y^{-1}\alpha|_{(0,y)} .
\]
The atoms in brackets are present only for free letters. The atom $\delta_{y-}$ stands immediately to the right of $\delta_y$ and to the left of all other positions smaller than $y$.

\begin{lemma}\label{lem:jump}
Let $y_1,\dots,y_r\in(0,1)$ be distinct and different from $y$, and let $a\in\Z$. Let $M\to\infty$ or $M\to-\infty$, and let $y'=y'(M)<y$ with $y'\to y$. Let $M_c$ be the value of~\eqref{eq:M} for the positions $y_1,\dots,y_r$ with frequencies $\xi_1,\dots,\xi_r$, the position $y$ with frequency $M$, and the position $y'$ with frequency $a-M$. Then
\[
 2\pi iM\cdot M_c\longrightarrow\frac1{k!}\sum_{f\colon[r]\to[k]}\mathcal N\bigl(g_{f^{-1}(1)},\dots,g_{f^{-1}(k)};\e(-a\,\cdot)\bigr).
\]
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:word} with a level slightly above $y$, so that the two new elements are right elements. Let $\psi=\e(-M\,\cdot)$, $\psi^*=\e(-(a-M)\,\cdot)$, $A=A_M$, $A^*=A_{a-M}$. For given $f$ the new elements join letters $u$. The element at $y$ contributes $[\delta_y\otimes\psi]+y^{-1}\alpha_u|_{(0,y)}\otimes A\chi_u$, the element at $y'$ contributes the same with $y'$, $\psi^*$, $A^*$, and if both join the same letter, the contribution is $[\delta_{y'}\otimes y^{-1}A\psi^*]+(yy')^{-1}\alpha_u|_{(0,y')}\otimes AA^*\chi_u$. If $u$ contains a left element, these contributions are $0$, in accordance with $g_I=0$, because then $\alpha_u$ is supported in $(y,1)$. The masses $V_\tau$ converge as $y'\to y$. For the densities we use the following limits. In them $\theta=\e(-a\,\cdot)$, the letters $p\ne q$ carry the displayed densities, all other letters keep theirs, and all functions $\chi$ are trigonometric polynomials:
\begin{align*}
 2\pi iM\,T_\tau(\psi_p,\psi^*_q)&\to\Delta^{pq}_\tau(\theta),&
 2\pi iM\,T_\tau((A\chi)_p,\psi^*_q)&\to-\Delta^{pq}_\tau(\theta\chi),\\
 2\pi iM\,T_\tau(\psi_p,(A^*\chi)_q)&\to-\Delta^{pq}_\tau(\theta\chi),&
 2\pi iM\,T_\tau((A\chi)_p,(A^*\chi')_q)&\to\Delta^{pq}_\tau(\theta\chi\chi'),\\
 2\pi iM\,T_\tau((A\psi^*)_q)&\to\sum_{p\ne q}\Delta^{pq}_\tau(\theta\chi_p),&
 2\pi iM\,T_\tau((AA^*\chi)_q)&\to-\sum_{p\ne q}\Delta^{pq}_\tau(\theta\chi_p\chi).
\end{align*}
The first limit follows from one integration by parts in the value of $p$: the boundary terms and the integral with the derivative still contain the oscillating factor $\psi^*$ and vanish in the limit by the Riemann--Lebesgue lemma, and the jump at $w_p=w_q$ gives $\Delta^{pq}_\tau(\psi\psi^*)$ with $\psi\psi^*=\theta$. In the same way $2\pi iM\,T_\tau((\chi\psi)_p,(\chi'\psi^*)_q)\to\Delta^{pq}_\tau(\theta\chi\chi')$ for fixed $\chi$, $\chi'$. For the next three limits we use $A\chi=-\chi\psi-\chi'(1-\psi)/(2\pi iM)$ and the corresponding formula for $A^*$. The second term, multiplied by $2\pi iM$, stays bounded, and the density of the other letter oscillates or is also of order $1/M$, so it contributes nothing in the limit. The last two limits follow from the second and the fourth by~\eqref{eq:sumA}, applied with $A$ to the letters with the density $\psi^*$ or $A^*\chi$ for $q$.

Collect the coefficients of $\Delta^{pq}_\tau(\theta\chi_p\chi_q)$ for a fixed ordered pair. The first four limits give the measure $([\delta_y]-y^{-1}\alpha_p|_{(0,y)})\otimes([\delta_{y-}]-y^{-1}\alpha_q|_{(0,y)})$ for the letters $p$, $q$, and the last two give $y^{-1}\alpha_p\otimes([\delta_{y-}]-y^{-1}\alpha_q|_{(0,y)})$. The sum is $\alpha_p^\uparrow\otimes\alpha_q^\downarrow$. This holds with the versions of $g_I$ for the level $y$, since no $y_i$ lies in $[y',y]$ for large $|M|$.
\end{proof}

\subsection{Vanishing}
\begin{proposition}\label{prop:van}
Let $c\in\mathcal L_k$, let $y\in(0,1)$ be rational, and let $m\ge1$. For $i=1,\dots,m$ let $\alpha_i$ be a bounded measurable density on $(0,1)$ with $\int_0^y\alpha_i=0$ and $\chi_i$ a bounded measurable function on $[0,1]$ with $\int_0^1\chi_i=0$. Let $\theta$ be bounded and measurable. Then
\[
 \sum_{e\colon[m]\hookrightarrow[k]}\mathcal N_e(\theta)=0,
\]
where $\mathcal N_e$ is~\eqref{eq:N} with $\alpha_i\otimes\chi_i$ as the letter $e(i)$ and free letters in the other places.
\end{proposition}
\begin{proof}
\emph{Step 1.} Let $y_1,\dots,y_m\in(0,1)$ be distinct and different from $y$, let $\xi_i\ne0$ and $a\in\Z$. We claim that
\begin{equation}\label{eq:step1}
 \sum_{f\colon[m]\to[k]}\mathcal N\bigl(g_{f^{-1}(1)},\dots,g_{f^{-1}(k)};\e(-a\,\cdot)\bigr)=0 .
\end{equation}
Let $C=\sum\xi_i/y_i$, and suppose first that the $y_i$ are rational and $a+Cy\ne0$. The equation $M/y+(a-M)/y'+C=0$ has the rational solution $y'=y\,(M-a)/(M+Cy)=y-y(a+Cy)/M+O(M^{-2})$. If $M$ has the same sign as $a+Cy$ and $|M|$ is large, then $y'<y$, and $c\in\mathcal L_k$ gives $M_c=0$. Lemma~\ref{lem:jump} gives~\eqref{eq:step1}. The left-hand side is continuous in $(y_1,\dots,y_m)$ as long as the order of $y,y_1,\dots,y_m$ does not change, and the excluded points are nowhere dense because $m\ge1$. So~\eqref{eq:step1} holds in general.

\emph{Step 2.} We show the proposition for the letters $\lambda_{y_i}\otimes\chi_i$ with trigonometric polynomials $\chi_i$ of mean $0$ and $\theta=\e(-a\,\cdot)$, by induction on $m$. By multilinearity let $\chi_i=\psi_i$. Group the maps $f$ in~\eqref{eq:step1} according to the partition of $[m]$ into the sets $f^{-1}(u)\ne\emptyset$. A partition into $m'<m$ sets gives the sum over all embeddings $[m']\hookrightarrow[k]$ for the letters $g_I$. These are $0$ or have the form $\lambda_{y_{i_0}}\otimes\chi$ with a trigonometric polynomial $\chi$ of mean $0$, so the sum vanishes by induction. What remains is the partition into $m$ sets, and this is the claim.

\emph{Step 3.} We replace the measures $\lambda_{y_i}$ by general $\alpha_i$, one after the other. Fix all letters except the $i$-th. The sum is $\int H\,d\alpha_i$ for a bounded measurable function $H$ on $(0,1)$ that does not depend on $\alpha_i$; this is also correct for atoms at points that are not atoms of other letters. We know that $\int H\,d\lambda_z=0$ for all $z$ outside a finite set. For $z<y$ this reads $H(z)=z^{-1}\int_0^zH$. The primitive $P(z)=\int_0^zH$ satisfies $P'=P/z$ almost everywhere, so $P(z)=Bz$, and $H=B$ almost everywhere on $(0,y)$. For $z>y$ it reads $H(z)=-z^{-1}\int_z^1H$, and in the same way $\int_z^1H=B'z$ with $B'=0$ because of $z\to1$, so $H=0$ almost everywhere on $(y,1)$. Hence $\int H\alpha_i=B\int_0^y\alpha_i=0$.

\emph{Step 4.} Similarly we replace the functions $\chi_i$ and $\theta$. As a function of $\chi_i$ the sum is $\int\chi_iH$ with a bounded measurable $H$ on $[0,1]$. It vanishes for all $\chi_i=\e(-\xi\,\cdot)$ with $\xi\ne0$. So all Fourier coefficients of $H$ except the constant one are $0$, $H$ is constant almost everywhere, and $\int\chi_iH=0$ if $\int\chi_i=0$. As a function of $\theta$ the sum vanishes for all characters, including the trivial one, and hence for all bounded $\theta$.
\end{proof}

\subsection{Blocks}
\begin{proof}[Proof of Proposition~\ref{prop:sub}]
Let $c\in\mathcal L_k$, $\pi\in S_k$, and let $i<s$ be places with $\pi_i=\pi_s+1$. We write the swap condition in terms of $\pi$: the number
\[
 D(\pi)=c(\pi)-c(\pi'),\qquad\pi'=\pi\text{ with the letters at $i$ and $s$ exchanged},
\]
does not change if the letter $\pi_s$ is moved to another place $s'>i$ while all other letters keep their order. (With $u$ the word $\pi$ without its letter at the place $s$, this is $d_{i,s}(u)=d_{i,s'}(u)$.) We identify letters with their places in $\pi$, so $j$ is the letter $\pi_j$.

\emph{The background.} Let $\mu$ be an order of the letters that arises from $1,\dots,k$ by moving $s$ to a place after $i$. Choose rational numbers $a_j,b_j>0$ for $j=1,\dots,k$ with $\sum a_j+\sum b_j=1$, and let $y=\sum b_j$. Divide $(0,y)$ into intervals $R_j$ of length $b_j$ and $(y,1)$ into intervals $L_j$ of length $a_j$, where in both cases the intervals are arranged from left to right (that is, by decreasing position) in the order $\mu$. Divide the interval $(0,1)$ of values into \emph{windows} $W_j$ of length $b_j/y$, arranged like the numbers $\pi_j$. Let $\omega_j=(y/b_j)\one_{W_j}$ be the uniform density of $W_j$. A point in $R_j$ gets a value in $W_j$, and a point in $L_j$ gets a value in $W_{j^*}$, where $j^*=j$ for $j\ne s$ and $s^*=i$. So
\[
 \beta(\zeta,x)=\sum_j\one_{R_j}(\zeta)\,\omega_j(x)+\sum_j\one_{L_j}(\zeta)\,\omega_{j^*}(x)
\]
is the density of a random point, with uniform position, and no point to the left of $y$ has a value in $W_s$. Since $\sum_jb_j\omega_j=y$, we have
\[
 \beta=1+\sum_j\bigl(\one_{R_j}-\tfrac{b_j}y\one_{(0,y)}\bigr)\otimes(\omega_j-1)+\sum_j\one_{L_j}\otimes(\omega_{j^*}-1).
\]
All terms except the first satisfy the hypotheses of Proposition~\ref{prop:van}. Let $\mathcal N^\beta(\theta)$ be the sum of $\mathcal N$ over all ways to put the $2k+1$ terms of this expansion, with the first one as a free letter, into the $k$ letters. Group the summands by the number $m$ of letters that are not free. For $m\ge1$ the group vanishes by Proposition~\ref{prop:van}, because its sum over all choices of $m$ terms and all embeddings is $m!$ times the group. Hence, with $\theta=\omega_s$,
\begin{equation}\label{eq:bg}
 \mathcal N^\beta(\omega_s)=\mathcal N^{\text{free}}(\omega_s) .
\end{equation}
The right-hand side depends on $y$ and $W_s$, but not on the order $\mu$.

\emph{Expansion in blocks.} We compute $\mathcal N^\beta(\omega_s)$ from the other expression for $\beta$. For fixed $\tau$, $p$, $q$ the summand of~\eqref{eq:N} is an integral of a product over the letters, so only the sum of the expansion terms in each letter matters. For $u\ne p,q$ this sum is $\beta$. For $p$ it is $\delta_y+y^{-1}\one_{(y,1)}\beta$, and for $q$ it is $\delta_{y-}-y^{-1}\one_{(0,y)}\beta$, where the value $x$ of both letters lies in $W_s$. For $x\in W_s$ we have $\one_{(y,1)}(\zeta)\beta(\zeta,x)=0$ and $y^{-1}\one_{(0,y)}(\zeta)\beta(\zeta,x)=b_s^{-1}\one_{R_s}(\zeta)$. So $p$ stands at $y$, and $q$ stands either immediately to the right of $p$, with the sign $+$, or at a uniform point of $R_s$, with the sign $-$. The other $k-2$ letters are distributed over the blocks $R_j$, $L_j$. If a letter is in a given block, its position is uniform there and its value is uniform in the corresponding window. The probability of an order of the positions and of an order of the values depends only on the blocks, not on their lengths, because orders are invariant under increasing maps. Therefore
\[
 \mathcal N^\beta(\omega_s)=\sum_Bx_{B_1}\cdots x_{B_{k-2}}\,X_\mu(B),
\]
where $B$ runs over the ordered choices of $k-2$ blocks, $x_B$ is the length of the block $B$, and $X_\mu(B)$ does not depend on the lengths.

\emph{Comparison of coefficients.} This is a homogeneous polynomial $Q_\mu$ of degree $k-2$ in the $2k$ variables $a_j$, $b_j$. By~\eqref{eq:bg}, $Q_\mu-Q_{\mu'}$ vanishes for any two orders $\mu$, $\mu'$ as above at all positive rational points with $\sum a_j+\sum b_j=1$. By homogeneity it vanishes at all positive rational points, so $Q_\mu=Q_{\mu'}$. Compare the coefficients of
\[
 \prod_{j<i}a_j\prod_{j>i,\,j\ne s}b_j .
\]
They come from the choices in which the $k-2$ letters occupy the blocks $L_j$, $j<i$, and $R_j$, $j>i$, $j\ne s$, one each. The positions of the letters are then in a fixed order. If $q$ stands immediately to the right of $p$, then no letter is in $R_s$ or $L_s$. From left to right the letters occupy the blocks $L_j$ with $j<i$, the two places at $y$, and the blocks $R_j$ with $j>i$, $j\ne s$, in both cases with increasing $j$. This order and the windows are the same for $\mu$ and $\mu'$, and so is the contribution. If $q$ is in $R_s$, the $k$ letters have the positions of the letters of $\pi$ in the order $\mu$, with $p$ in the place of the letter $i$ and $q$ in the place of $s$. Their values are ordered like the numbers $\pi_j$ if $p$ counts as larger than $q$, and with $\pi_i$ and $\pi_s$ exchanged otherwise. Here we use that $\pi_i$ and $\pi_s$ are adjacent. So this contribution is $-D$ of the word that $\pi$ becomes in the order $\mu$, times a positive number that is the same for $\mu$ and $\mu'$ and counts the names of the letters. Hence $D$ has the same value for both orders.
\end{proof}

\section{The remaining conditions}\label{sec:count}
\subsection{A basis for the swap condition}
Let $\omega=(a,b)$ with $a\in\Z_{\ge0}^\rho$, $b\in\Z_{\ge1}^\rho$, $\rho=\rho(\omega)\ge0$, and $N(\omega)=\rho+\sum a_i+\sum b_i\le k$. For given $\rho$ the $2\rho$ nonnegative integers $a_i$, $b_i-1$ have sum at most $k-2\rho$, so there are $\binom k{2\rho}$ such $\omega$, and $\sum_\rho\binom k{2\rho}=2^{k-1}$ in total. For $\alpha\in S_k$ let $c_\omega(\alpha)$ be the number of \emph{configurations}: places $p_1<\dots<p_\rho$ in $\alpha$, for every $i$ a set $A_i$ of $a_i$ places before $p_i$, and a set $B_i$ of $b_i$ places after $p_i$ whose letters are smaller than $\alpha_{p_i}$, where $\{p_1\},\dots,\{p_\rho\},A_1,\dots,A_\rho,B_1,\dots,B_\rho$ are pairwise disjoint.

\begin{lemma}\label{lem:cswap}
$c_\omega\in\mathcal S_k$.
\end{lemma}
\begin{proof}
Compare the words $u^+_{i,s}$ and $u^-_{i,s}$. All comparisons of values are the same, except the one between the places $i$ and $s$. Since $i<s$, a given choice of places and sets that is a configuration in one of the words but not in the other must have $i=p_t$ and $s\in B_t$ for some $t$, and then it is a configuration in $u^+_{i,s}$. So $c_\omega(u^+_{i,s})-c_\omega(u^-_{i,s})$ is the number of configurations in $u^+_{i,s}$ with $i=p_t$ and $s\in B_t$ for some $t$. Removing the place $s$ gives a bijection to the configurations in $u$ with $i=p_t$ in which $B_t$ has one element less. Their number does not depend on $s$.
\end{proof}

For nonzero integers $\xi_i$ put $s_i=2\pi\sqrt{-1}\,\xi_i$ and $U_i=y_i/s_i$. For $b\ge1$ repeated integration by parts gives
\begin{equation}\label{eq:q}
 q_b(\xi_i):=\int_0^1x^b\e(-\xi_ix)\,dx=-\sum_{j=1}^b\frac{b!}{(b-j+1)!}\,s_i^{-j}.
\end{equation}
\begin{lemma}\label{lem:Mc}
Let $r\ge1$ and let all $\xi_i$ be nonzero.
\begin{enumerate}
\item[(i)] If $r>\rho(\omega)$, then $M_{c_\omega}(\xi,y)=0$.
\item[(ii)] If $r=\rho(\omega)$, then $M_{c_\omega}(\xi,y)=\Pi_\omega(y,U)$ with
\[
 \Pi_\omega(y,U)=\frac1{(k-N(\omega))!}\prod_{i=1}^r\frac{(1-y_i)^{a_i}}{a_i!}\cdot\frac{y_i^{b_i}q_{b_i}(\xi_i)}{b_i!}.
\]
\end{enumerate}
$\Pi_\omega$ is a polynomial in $y_1,\dots,y_r,U_1,\dots,U_r$ of total degree at most $k-r$ and is divisible by $U_1\cdots U_r$. For fixed $r$ the polynomials $\Pi_\omega$ with $\rho(\omega)=r$ are linearly independent.
\end{lemma}
\begin{proof}
Let $N=N(\omega)$ and
\[
 G_\omega(\sigma)=\sum_{0\le p_1<\dots<p_\rho<n}\ \prod_{i=1}^\rho\binom{p_i}{a_i}\binom{L_{p_i}(\sigma)}{b_i}.
\]
This counts configurations in $\sigma$ without the condition that sets for different $i$ are disjoint from each other and from the $p_j$. Such a generalized configuration uses a set of $m\le N$ positions, and whether it is one depends only on the relative order of these letters. The set lies in $\binom{n-m}{k-m}$ sets of $k$ positions. Let $c^{(n)}_\omega(\alpha)$ be the sum of $\binom{n-N}{k-N}\binom{n-m}{k-m}^{-1}$ over the generalized configurations in $\alpha$. Then $F_{c^{(n)}_\omega}=\binom{n-N}{k-N}G_\omega$. For $m=N$ the summand is $1$, and these are the configurations in the original sense. For $m<N$ it is $O(1/n)$. Hence $c^{(n)}_\omega\to c_\omega$, and by Theorem~\ref{thm:asym}, applied to the bounded sequence $c^{(n)}_\omega$, and by the linearity of $M_c$ in $c$,
\[
 M_{c_\omega}(\xi,y)=\lim_{n\to\infty}n^{r-k}\binom{n-N}{k-N}\,\E\Bigl[G_\omega\prod_{i=1}^r\e(-\xi_iL_{p_i}/m_{p_i})\Bigr].
\]
The digits are independent, and $\E[\e(-\xi_iL_{p_i}/m_{p_i})]=0$ for large $n$. So a summand of $G_\omega$ contributes only if its positions include $p_1,\dots,p_r$. This is impossible for $r>\rho$, and for $r=\rho$ only the summand for $p_1,\dots,p_r$ remains. Since $p_i/n\to1-y_i$, and $L_{p_i}/m_{p_i}$ is uniform on $\{0,1/m_{p_i},\dots,1-1/m_{p_i}\}$, the expectation is $n^{\sum a_i+\sum b_i}$ times $\prod_i\frac{(1-y_i)^{a_i}}{a_i!}\frac{y_i^{b_i}q_{b_i}(\xi_i)}{b_i!}+o(1)$. As $\sum a_i+\sum b_i+k-N=k-r$, this proves (i) and (ii).

By~\eqref{eq:q}, $y_i^bq_b(\xi_i)=-\sum_{j=1}^b\frac{b!}{(b-j+1)!}y_i^{b-j}U_i^j$. This is homogeneous of degree $b$, divisible by $U_i$, and contains $U_i^b$ with the coefficient $-b!$. The degree of $\Pi_\omega$ is therefore at most $N-r\le k-r$. In one pair of variables, the polynomials $(1-y)^a\,y^bq_b$ with $a\ge0$, $b\ge1$ are linearly independent, because the highest power of $U$ in them is $U^b$ with the coefficient $-b!(1-y)^a$. Products of linearly independent families in separate variables are linearly independent.
\end{proof}

A polynomial in $y$, $U$ that vanishes for all $1>y_1>\dots>y_r>0$ and all $U_i=y_i/s_i$ with nonzero integers $\xi_i$ is $0$, because for fixed $y$ every $U_i$ takes infinitely many values.

\begin{proposition}\label{prop:basis}
The functions $c_\omega$ with $N(\omega)\le k$ form a basis of $\mathcal S_k$. In particular $\dim\mathcal S_k=2^{k-1}$.
\end{proposition}
\begin{proof}
Let $\sum\lambda_\omega c_\omega=0$ with some $\lambda_\omega\ne0$, and let $r$ be the largest $\rho(\omega)$ with $\lambda_\omega\ne0$. If $r\ge1$, then $\sum_{\rho(\omega)=r}\lambda_\omega\Pi_\omega=0$ by Lemma~\ref{lem:Mc}(i),(ii), against the linear independence of the $\Pi_\omega$. If $r=0$, then $\lambda_\omega c_\omega=0$ with $c_\omega=1$, which is impossible. So the $2^{k-1}$ functions $c_\omega$ are linearly independent. They lie in $\mathcal S_k$, and $\dim\mathcal S_k\le2^{k-1}$ by Proposition~\ref{prop:swap}.
\end{proof}

\subsection{Divisibility}
\begin{lemma}\label{lem:div}
Let $r\ge2$, and let $\Pi\in\C[y_1,\dots,y_r,U_1,\dots,U_r]$ vanish at $U_i=y_i/s_i$ for all nonzero integers $\xi_i$ and all rational $1>y_1>\dots>y_r>0$ with $\sum\xi_i/y_i=0$. Then $\Pi$ is divisible by $U_1\cdots U_r\cdot e$ if it is divisible by $U_1\cdots U_r$, where $e=\sum_i\prod_{j\ne i}U_j$.
\end{lemma}
\begin{proof}
For fixed $\xi$ and $t_i=1/y_i$ the conditions $\sum\xi_it_i=0$ and $1<t_1<\dots<t_r$ describe an open subset of a rational hyperplane, which may be empty and in which the rational points are dense. By continuity $\Pi$ vanishes at $U_i=y_i/s_i$ also for real $y$ with $\sum\xi_i/y_i=0$. With $\xi$ also $T\xi$ satisfies the condition for $T=1,2,\dots$, so $\Pi(y,U/T)=0$ for all $T$, and hence $\Pi(y,\mu U)=0$ for all $\mu\in\C$. So $\Pi(y,U)=0$ also for nonzero rational $\xi_i$ with $\sum\xi_i/y_i=0$.

Put $v_i=\xi_i/y_i$, so $U_i=1/(2\pi\sqrt{-1}\,v_i)$. Consider the real points $(y,v)$ with $1>y_1>\dots>y_r>0$, all $v_i\ne0$, and $\sum v_i=0$. Those with rational $v_iy_i$ are dense among them: given $(y^*,v^*)$, take rational $\xi_i$ close to $v_i^*y_i^*$, put $y_i=y_i^*$ for $i\ge2$, and let $y_1=-\xi_1/\sum_{i\ge2}(\xi_i/y_i^*)$. The denominator is close to $-v_1^*\ne0$, so $y_1$ is close to $y_1^*$, and $\sum\xi_i/y_i=0$. By continuity $\Pi$ vanishes at all these real points. Multiply $\Pi$ by a power of $\prod v_i$ to get a polynomial in $y$ and $v$. It vanishes on a nonempty open subset of the real points of $\C^r\times\{\sum v_i=0\}$ and therefore on this whole space. So $\Pi$ vanishes at the complex points with $\sum v_i=0$ and all $v_i\ne0$. In terms of $U$ these are the points with $e(U)=0$ and all $U_i\ne0$.

Write $e=U_re'+\prod_{j<r}U_j$ with $e'=\sum_{i<r}\prod_{j<r,j\ne i}U_j$. For $j<r$ setting $U_j=0$ in $e'$ leaves $\prod_{l<r,\,l\ne j}U_l\ne0$, so no $U_j$ with $j<r$ divides $e'$. Hence $e$ is a primitive polynomial of degree $1$ in $U_r$ and is irreducible. No $U_j$ divides $e$, so $\{e=0,\ \prod U_i=0\}$ is a proper closed subset of the irreducible variety $\{e=0\}$. So the points of $\{e=0\}$ with all $U_i\ne0$ are dense in $\{e=0\}$, and $\Pi$ vanishes on $\{e=0\}$. As $e$ is irreducible, $e$ divides $\Pi$. Since $e$ is coprime to $U_1\cdots U_r$, the claim follows.
\end{proof}

\begin{proposition}\label{prop:count}
$\dim(\mathcal L_k\cap\mathcal S_k)\le a_k$.
\end{proposition}
\begin{proof}
Let $\mathcal V=\mathcal L_k\cap\mathcal S_k$, and let $\mathcal V_r$ be the space of those $c=\sum\lambda_\omega c_\omega\in\mathcal V$ with $\lambda_\omega=0$ for $\rho(\omega)>r$. For $r\ge1$ map $c\in\mathcal V_r$ to $\Pi_c=\sum_{\rho(\omega)=r}\lambda_\omega\Pi_\omega$. The kernel is $\mathcal V_{r-1}$ by Lemma~\ref{lem:Mc}, and $\Pi_c(y,U)=M_c(\xi,y)$ for $r$ positions.

We have $\dim\mathcal V_0\le1$. For $r=1$ the number of $\omega$ with $\rho(\omega)=1$ is $\binom k2$, so $\dim\mathcal V_1/\mathcal V_0\le\binom k2$. Let $r\ge2$. As $c\in\mathcal L_k$, Lemma~\ref{lem:div} gives $\Pi_c=U_1\cdots U_r\,e\,Q$ with a polynomial $Q$ in the $2r$ variables $y_i$, $U_i$ of degree at most $(k-r)-r-(r-1)=k+1-3r$. The space of these $Q$ has dimension $\binom{k+1-3r+2r}{2r}=\binom{k+1-r}{2r}$, and it is $0$ for $3r>k+1$. So $\dim\mathcal V_r/\mathcal V_{r-1}\le\binom{k+1-r}{2r}$ for all $r\ge0$, and the sum over $r$ is $a_k$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Propositions~\ref{prop:limit}, \ref{prop:sub}, and~\ref{prop:count}, for large $n$
\[
 \dim H(k,n)\le\dim\mathcal L_k=\dim(\mathcal L_k\cap\mathcal S_k)\le a_k ,
\]
and (B) gives $\dim H(k,n)\ge a_k$.
\end{proof}
It also follows that $\dim\mathcal L_k=a_k$, and that the spaces $H(k,n)$ converge to $\mathcal L_k$ for $n\to\infty$: the Grassmannian is compact, and by the proof of Proposition~\ref{prop:limit} the limit of every convergent subsequence is contained in $\mathcal L_k$ and has the same dimension $a_k$.

\section{Formalization and checks}\label{sec:formal}
\paragraph{Lean.} Theorem~\ref{thm:main} is formalized in Lean~4~\cite{lean} (\texttt{v4.36.0}) with Mathlib~\cite{mathlib} (tag \texttt{v4.36.0}), in the file \mbox{\texttt{Proofs/LehmerTop.lean}} of \url{https://github.com/wray-lee/oeis-conjectures-lean} (commit \nolinkurl{7a8365f49991879caf5c481d3fa9b27f724b5975}):
\begin{verbatim}
theorem finrank_homSpace_eventually (k : N) :
  exists n0, forall n >= n0,
    Module.finrank Q (LehmerHomomesy.homSpace k n) =
      sum r in range (k + 1), (k + 1 - r).choose (2 * r)
\end{verbatim}
(symbols transcribed to ASCII; \texttt{N} and \texttt{Q} stand for the natural and the rational numbers). Here \texttt{homSpace k n} is the space of rational vectors $c$, indexed by the permutations of $k$ letters, for which $F_c$ has the same average on all orbits of $T$ on $S_n$. The subtraction is that of natural numbers; it does not matter, because $r\le k$. \texttt{\#print axioms} reports only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.

The formal proof follows the sections of this paper. The main files are:
\begin{itemize}\setlength{\itemsep}{0pt}
\item \path{LehmerSwap.lean}, \path{LehmerSwapEq.lean}: Propositions~\ref{prop:swap} and~\ref{prop:basis};
\item \path{LehmerFin_Limit.lean}: the convergence in Theorem~\ref{thm:asym};
\item \path{LehmerFin_Reson.lean}: the steps of Proposition~\ref{prop:limit};
\item \path{LehmerDen_Side.lean}, \path{LehmerDen_JumpW.lean}: Lemmas~\ref{lem:word} and~\ref{lem:jump};
\item \path{LehmerDen_Ext.lean}: Proposition~\ref{prop:van};
\item \path{LehmerDen_SwapCond.lean}: Proposition~\ref{prop:sub};
\item \path{LehmerPi_Div.lean}, \path{LehmerTop_Count.lean}: Lemma~\ref{lem:div} and Proposition~\ref{prop:count}.
\end{itemize}
Some details differ. In Lean, Theorem~\ref{thm:asym} is proved as a limit statement without the error term, which the proof of Theorem~\ref{thm:main} does not need; the swap condition is stated as in the proof of Proposition~\ref{prop:sub}; and the lower bound (B) is proved for $n\ge(k+2)^2$ only, which suffices here.

\paragraph{Numerical checks.} The proof does not use computations. We compared some of its steps with calculations: the dimension of $\mathcal S_k$ for $2\le k\le7$ and Lemma~\ref{lem:Mc} for $3\le k\le6$ modulo the prime $2^{31}-1$, with a random residue in place of $1/(2\pi\sqrt{-1})$; and Lemmas~\ref{lem:word} and~\ref{lem:jump} in floating-point arithmetic with trigonometric polynomials for $k=3$ and $k=4$ and several coefficient vectors. All agreed.

\section{Open questions}
The proof gives no bound for $n_0(k)$. For $3\le k\le7$ one can take $n_0(k)=2k$~\cite{lower}, and we do not know whether this holds for all $k$. An effective version would need explicit constants in Theorem~\ref{thm:asym} and explicit independent functionals in the proof of Proposition~\ref{prop:limit}. By (A) it would be enough to find, for each $k$, one $n$ with $\dim H(k,n)\le a_k$.

A search on 23 December 2026 (arXiv, Zenodo, GitHub, OEIS, and the web) found no earlier work on the dimension of $H(k,n)$ other than~\cite{combos,lower}.

\section*{Acknowledgments}
This paper and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}